\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Sharp Noiseless Out-of-Band Extrapolation of a Positive Thermal Relaxation Spectrum}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\ ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{J299-A, Revision 1\quad December 27, 2026}
\begin{document}\maketitle
\begin{abstract}
We study a scalar passive Stieltjes response with unknown positive probability spectrum on a fixed compact interval of strictly positive relaxation rates. Both real and imaginary parts of the response are measured exactly at $n$ distinct frequencies in a prescribed calibration band, while the desired frequency lies below that band. We prove matching two-sided bounds, uniform even for arbitrarily clustered calibration tags, for the worst-case diameter of observationally indistinguishable targets. The exponential factors are products of disk pseudohyperbolic distances for conjugate calibration poles, or equivalently sums of Green functions of the slit-plane rate domain. A reciprocal-symmetric rational Chebyshev construction gives the upper bound. An explicit arcsine-weighted positive pair realizes the lower bound with exactly identical data and equal mass; it is not an extremizer in an arbitrary bounded analytic class. Strict monotonicity of the paired Green exponent proves that near-endpoint concentration, in the empirical sense, is necessary and sufficient for optimal asymptotic exponent. A fixed-noise obstruction shows why this concentration conclusion cannot be transferred to noisy calibration. These results determine a precise physical-prior-dependent extrapolation information boundary rather than an apparatus-specific calibration prescription.
\end{abstract}

\section{Introduction}
Thermal calibration at accessible frequencies is often used to infer a response at a different physical frequency. A bounded analytic response and its actual passive relaxation spectrum, however, define different information classes. An upper extrapolation estimate valid for the former need not describe the fundamentally attainable precision for the latter, even if both satisfy the same stability assumptions.

Classical rational Chebyshev functions and rational inequalities with prescribed poles provide a natural approximation framework \cite{bez}. Multipoint Pad\'e approximation of a fixed Markov function uses related geometry \cite{gonchar}. In either case, obtaining a uniform indistinguishable \emph{positive} pair, with known mass and a prescribed finite set of complex calibration observations, is a separate issue. The asymptotic convergence rate for a particular fixed measure does not itself solve this two-world minimax decision problem or optimize the actual calibration locations.

General stable rational perturbations, positive finite-pole examples without
a fixed equal-mass constraint, and bounded analytic half-plane extrapolation
give different information classes. Neither a lower pair with unequal mass
nor a bound for the larger bounded analytic class establishes the matching
worst-case rate in the fixed compact positive probability class. We retain the physical passive response but narrow the prior to positive compact probability spectra. We ask what is the best possible exact-data worst-case extrapolation exponent when only actual calibration frequencies from a separated band are allowed. The distinction from noisy calibration is central: an optimal exact-data design may be a poor practical noise-stable design.

\section{Model and result}
Let $I=[a,b]$ with $0<a<b<\infty$, and suppose $\mu$ is any Borel probability measure on $I$. The passive response is
\[
 H_\mu(s)=\int_I\frac{\mu(\mathrm dx)}{s+x}.
\]
For $\Re s\ge0$ it is analytic and has positive real part; the corresponding time-domain impulse response is a positive mixture of exponential relaxations. No bound on density, spectral derivatives or pole number is assumed, and the total mass is independently known. Fix
$0<\omega_*<\omega_c<\omega_d<\infty$.
A design $W=(\omega_1,\ldots,\omega_n)$ consists of distinct actual frequencies $\omega_j\in[\omega_c,\omega_d]$ chosen in advance. Both quadratures of $H_\mu(i\omega_j)$ are known exactly. There is no minimum spacing and no direct measurement of frequency derivatives.

Define the worst-case target ambiguity
\begin{equation}\label{diam}
 A(W)=\sup_{\substack{\mu,\nu\text{ probabilities on }I\\
 H_\mu(i\omega_j)=H_\nu(i\omega_j),\ 1\le j\le n}}
 |H_\mu(i\omega_*)-H_\nu(i\omega_*)|,
 \qquad A_n=\inf_W A(W).
\end{equation}
This is the diameter over all compatible pairs, not the diameter at each individual record. The minimax estimation risk is between $A(W)/2$ and $A(W)$ by the two-point argument and selecting a compatible target, respectively.

Set $m=(a+b)/2$, $h=(b-a)/2$, and $D=\widehat{\mathbb C}\setminus I$. For $z\in D$ write
\[
 S(z)=\sqrt{(z-a)(z-b)},\quad S(z)\sim z-m\text{ at infinity},\qquad
 q(z)=\frac{h}{z-m+S(z)},\quad q(\infty)=0.
\]
The map $q:D\to\mathbb D$ is conformal, with inverse $z=m+\tfrac h2(q+q^{-1})$ including the point at infinity, and $q(\bar z)=\overline{q(z)}$. Put $z_*=-i\omega_*$, $u=q(z_*)$, $v(\omega)=q(-i\omega)$, and
\[
 \rho(u,v)=\left|\frac{u-v}{1-\bar vu}\right|,qquad
 r(\omega)=\rho(u,v(\omega))\rho(u,\overline{v(\omega)}),\quad
 P(W)=\prod_{j=1}^n r(\omega_j).
\]
All factors lie strictly between zero and one by the separated bands. Denote the Green function of $D$ with pole $p$ by $G_D(z,p)=-\log\rho(q(z),q(p))$.
\begin{theorem}[Uniform sharp noiseless exponent]\label{main}
There exist fixed positive constants $C_-,C_+$, independent of $n$ and the separation of the actual tags, such that
\begin{equation}\label{two}
 C_- P(W)\le A(W)\le C_+P(W).
\end{equation}
In fact one can take
\[
 C_-=2|u|/|S(z_*)|,\qquad
 C_+=4/\bigl(\sqrt{a^2+\omega_*^2}\,[1-r(\omega_d)^2]\bigr).
\]
The function $r$ is strictly increasing on the calibration band. Consequently
\[
 C_-r(\omega_c)^n\le A_n\le C_+r(\omega_c)^n,qquad
 \lim_{n\to\infty}-\frac1n\log A_n
 =G_D(z_*,-i\omega_c)+G_D(z_*,i\omega_c).
\]
For any triangular array of distinct designs, its limiting ambiguity exponent equals the optimal one if and only if the empirical frequency measures converge weakly to $\delta_{\omega_c}$. A finite-$n$ exact minimizing design or exact prefactor is not asserted.
\end{theorem}

\section{Real moment duality}
Define $f_z(x)=1/(z-x)$ and $F_\mu(z)=\int_I f_z\,\mathrm d\mu$; then $H_\mu(i\omega)=-F_\mu(-i\omega)$. A real signed measure is a difference of two probabilities if and only if its mass is zero and its total variation is at most two. Indeed its positive and negative Jordan masses equal some $t\le1$, and adding the same probability of mass $1-t$ to both gives the desired pair.

Writing $Q(x)=\prod_{j=1}^n(x^2+\omega_j^2)$, the real calibration span including mass is exactly
\[
 V_W=\operatorname{span}_{\mathbb R}
 \left\{1,\frac{x}{x^2+\omega_j^2},\frac{1}{x^2+\omega_j^2}:1\le j\le n\right\}
 =\{p/Q:p\in\mathbb R[x],\ \deg p\le2n\}.
\]
Partial fraction decomposition at the distinct conjugate poles proves the equality. The imaginary quadrature includes the nonzero factor $-\omega_j$, not an independent moment normalization. Known mass contributes precisely the constant constraint. An indistinguishable pair therefore has a signed difference that annihilates $V_W$ with variation at most two, and conversely every such difference is a legal pair.

For real continuous functions $g$ on $I$, real Hahn--Banach quotient duality and the Riesz representation imply that the supremum of $\int g\,\mathrm d\sigma$ over these signed differences is $2\operatorname{dist}_\infty(g,V_W)$. Rotation of a complex number into its real part gives the exact real rational approximation characterization
\begin{equation}\label{dual}
 A(W)=2\max_{\theta\in[0,2\pi]}
 \operatorname{dist}_\infty(\Re(e^{i\theta}f_{z_*}),V_W).
\end{equation}
In particular a complex rational approximant gives an upper estimate by taking its rotated real part; there is no assumption that complex Hahn--Banach extremizers are real positive spectral pairs.

\section{A rational extrapolation certificate}
Use a product of paired Blaschke factors
\[
 B(t)=\prod_{j=1}^n
 \frac{(t-v_j)(t-\bar v_j)}
 {(1-\bar v_j t)(1-v_j t)},\qquad v_j=q(-i\omega_j).
\]
Each pair has real coefficients and product with its value at $1/t$ exactly one. Thus $B(1/t)=B(t)^{-1}$, $|B(t)|=1$ on the circle, $B(0)=\prod_j|v_j|^2>0$, and $|B(u)|=P(W)$. Construct the reciprocal-invariant rational function
\begin{equation}\label{rational}
 R(z)=\tfrac12(B(q(z))+B(q(z))^{-1}).
\end{equation}
The invariant rational field under $t\mapsto1/t$ is generated by $t+t^{-1}$, so $R$ is rational in $z$. Its only possible finite poles are simple at $\pm i\omega_j$: poles or zeros of $B$ are $v_j,\bar v_j$ or their reciprocals. At the branch points $q=\pm1$ every factor is finite and nonzero. At infinity $q=0$ so $R$ is finite. Thus $R=N/Q$ for a real polynomial $N$ of degree at most $2n$ (allowing cancellations). The boundary values at $I$ are reciprocal circle points; $R(x)$ is the real part of the product of unit boundary phases, so $\|R\|_{\infty,I}\le1$.

At the target the reverse triangle inequality gives $|R(z_*)|\ge(1/P-P)/2>0$. Then
\[
 L(x)=\frac{1-R(x)/R(z_*)}{z_*-x}
\]
is in $V_W+iV_W$: after multiplication by $Q$, its numerator vanishes at $x=z_*$, and polynomial division leaves degree at most $2n-1$. The exact residual is $f_{z_*}-L=R(x)/[(z_*-x)R(z_*)]$. Integrating against a legal indistinguishable signed difference and using its total variation at most two gives
\begin{equation}\label{upper}
 A(W)\le \frac{4P(W)}{\sqrt{a^2+\omega_*^2}\,[1-P(W)^2]}.
\end{equation}
This proof uses no frequency gap between the tags. Compactness of the calibration band already gives a fixed strict upper bound on each $r$, and the strict monotonicity shown below yields the stated explicit constant.

\section{An explicit positive indistinguishable pair}
The analytical converse can be made entirely inside the physical probability class. Let $\lambda$ be the arcsine probability measure on $I$, the pushforward of $\mathrm d\theta/\pi$ for $0\le\theta\le\pi$ by $x=m+h\cos\theta$. Let $T(t)=tB(t)$ and define
\[
 d(x)=\Re T(e^{i\theta}),\quad \theta=\arccos((x-m)/h),\qquad
 \mathrm d\mu_\pm(x)=(1\pm d(x))\,\mathrm d\lambda(x).
\]
Since $T$ is analytic in a neighborhood of the closed disk, has real Taylor coefficients, $T(0)=0$ and unit boundary modulus, $|d|\le1$ and $\int d\,\mathrm d\lambda=0$. The latter is the zero constant Fourier coefficient, using evenness of the boundary real part. Hence both measures are genuine nonnegative probabilities on $I$. The integrable endpoint singularity in $\lambda$ is allowed by the Borel probability model; no extra smoothness constraint is silently introduced.

For any finite $z\in D$, let $t=q(z)$. The geometric-series identity
\[
 \frac1{z-m-h\cos\theta}
 =\frac{1+2\sum_{k\ge1}t^k\cos(k\theta)}{S(z)}
\]
follows from the inverse Joukowski formula and
$S(z)=h(t^{-1}-t)/2$. The series is absolutely convergent for $|t|<1$. Writing $T(t)=\sum_{k\ge1}c_k t^k$ with real $c_k$, its boundary real part is $\sum_{k\ge1}c_k\cos(k\theta)$ with absolute convergence for every finite design, since the poles lie outside the closed disk. Orthogonality on $[0,\pi]$ gives the exact transform
\[
 \int_I\frac{d(x)}{z-x}\,\mathrm d\lambda(x)
 =\frac{T(q(z))}{S(z)}.
\]
Consequently the difference of Cauchy transforms of the two probabilities is $2q(z)B(q(z))/S(z)$, with exact zeros at all the physical calibration poles. It vanishes to appropriate mass order at infinity. The target difference has modulus
\begin{equation}\label{lower}
 |F_{\mu_+}(z_*)-F_{\mu_-}(z_*)|
 =\frac{2|u|}{|S(z_*)|}P(W).
\end{equation}
There is no use of a nonpassive analytic lower extremizer or a measure with unequal mass. Strict positivity relative to the arcsine measure at all points could also be imposed by halving $d$, at cost of a fixed factor of two. The construction is explicitly a worst-case pair allowed to depend on the actual design; no bound of its oscillation derivatives uniform in $n$ is presumed.

\section{Optimal location of noiseless tags}
Simply maximizing the Green function to the closer of two conjugate poles does not optimize the paired exponent. We prove strict monotonicity of the sum. Put $p=-i\omega_*$ and let $\eta_p$ be harmonic measure of $I$ viewed from $p$ (disk Poisson measure pushed forward under the inverse boundary map, with the two faces of the slit combined). The measure is a probability and $\eta_{\bar p}=\eta_p$ by symmetry. For finite $z,p\in D$, $z\ne p$, Green symmetry and harmonic extension give
\begin{equation}\label{green}
 G_D(z,p)=-\log|z-p|+\int_I\log|z-x|\,\mathrm d\eta_p(x)+G_D(\infty,p).
\end{equation}
For example, fixing $z$, the function of $p$ on the left after moving the first and last terms is harmonic: the logarithm cancels the singularity at $z$, and subtraction of the Green function with pole at infinity cancels logarithmic growth there. Its boundary data are $\log|z-x|$ on both faces of the slit; the disk Poisson formula gives the integral. This also proves the identity in complex units up to the fixed normalization, which has no effect on derivatives.

Write $E(\omega)=-\log r(\omega)=G_D(-i\omega,p)+G_D(-i\omega,\bar p)$, using symmetry of $G_D$. For $\omega>\omega_*$ differentiate \eqref{green} on the compact separated band:
\begin{align}
 E'(\omega)&=-\frac1{\omega-\omega_*}-\frac1{\omega+\omega_*}
       +2\int_I\frac{\omega}{\omega^2+x^2}\,\mathrm d\eta_p(x)\notag\\
 &\le-\frac{2\omega}{\omega^2-\omega_*^2}+\frac{2\omega}{\omega^2+a^2}
 =-\frac{2\omega(a^2+\omega_*^2)}
 { (\omega^2-\omega_*^2)(\omega^2+a^2)}<0.\label{mono}
\end{align}
Therefore $r$ is strictly increasing. Since $P\le r(\omega_d)^n\le r(\omega_d)$, \eqref{upper} and \eqref{lower} give \eqref{two} with the claimed constants. Every design has $P\ge r(\omega_c)^n$. Conversely choose $n$ distinct frequencies arbitrarily close to $\omega_c$ so the infimum of the product is $r(\omega_c)^n$. This yields the two-sided bounds on $A_n$ and the limiting exponent.

More generally the uniform multiplicative constants imply for each triangular array
\[
 -n^{-1}\log A(W_n)=n^{-1}\sum_{j=1}^nE(\omega_{n,j})+O(1/n),
\]
with dimensional logarithms understood after multiplying by any fixed reference rate. Strict continuous decrease on a compact interval means the average tends to $E(\omega_c)$ precisely when the empirical measures concentrate at $\omega_c$: a fixed positive fraction outside any fixed near-endpoint neighborhood strictly lowers the limiting average. Actual distinct tags, for example $\omega_{n,j}=\omega_c+(\omega_d-\omega_c)j/n^2$ for $j=0,\ldots,n-1$, achieve $\log P=n\log r(\omega_c)+O(1)$. This reasoning optimizes the exponent, not the exact finite-$n$ diameter or complex minimax center.

\section{Why exact optimality does not settle noisy calibration}
The bounded analytic half-plane comparison with $\Re s>-\sigma_0$ and $0<\sigma_0<a$ gives a target-centered per-tag one-sided Blaschke factor
\[
 d_{\mathrm{HP}}(\omega)=
 \frac{\omega-\omega_*}{\sqrt{(\omega-\omega_*)^2+4\sigma_0^2}},
\]
with $|H_\mu|\le(a-\sigma_0)^{-1}$ there. For two responses agreeing at the prescribed frequencies, their difference is bounded by $2/(a-\sigma_0)$ and vanishes at each calibration tag. Dividing by the half-plane Blaschke product of these zeros gives an analytic function with the same sup-norm bound, by the maximum principle (or the disk bounded-function factorization under a conformal map). Evaluation at $i\omega_*$ gives the product of the displayed factors, multiplied by $2/(a-\sigma_0)$. This comparison does not use any inaccessible data. In $z=-s$ coordinates this half-plane is strictly inside $D$, and Green domain monotonicity implies its Green function for the lower-half-plane calibration pole is strictly smaller than that of $D$ (apply the maximum principle to the difference, with positive interior-boundary values). Thus the compact Stieltjes rate factor is strictly smaller than the one-sided historical factor and also incorporates the conjugate tag. Even if the real symmetry were imposed in the half-plane, the corresponding two pole Green terms are individually smaller than in $D$. This is a sharp replacement of that \emph{noiseless} exponent for the narrower prior; it does not contradict the original larger-class estimate.

In contrast, for fixed deterministic complex error radius $\delta>0$, take the explicit one-tag equal pair at $\omega_c$. Every probability response is frequency Lipschitz with constant $1/a^2$, by differentiating $1/(x+i\omega)$ under the integral. The difference of this fixed pair at any frequency within $\varepsilon$ of $\omega_c$ is at most $2\varepsilon/a^2$, while the target separation is the positive $C_- r(\omega_c)$. Thus if $\varepsilon\le a^2\delta$, any number of such clustered noisy calibration tags admits a common midpoint record. The exact exponent-optimal designs described above cannot guarantee decreasing error at fixed positive noise. More general noisy-calibration optimization (including its noise-dependent frequency design and conditioning), fixed-record target radii, unknown mass, and instrument-specific constraints are separate questions.

\paragraph{Reproducibility and scope.} The two standalone checkers include exact rational finite-pair moment nullity and reciprocal-invariance checks, and separate high-precision diagnostics of the arcsine pair, target transform, and explicit upper certificate for clustered frequencies. Numerical diagnostics do not certify arbitrary tag configurations; the analytical proof does. No external experimental data, finite-pole restriction, or arbitrary active transfer function is used, and no overall approximation-theory priority is claimed.
\section*{AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}